\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\usepackage{xcolor}
\hypersetup{pdftitle={Large square divisors of a linear form times a cubic},pdfauthor={Zhongpai Gao}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\PP}{\mathbb P_B}
\newcommand{\EE}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ep}{\varepsilon}
\newcommand{\id}{\mathbf 1}
\newcommand{\D}{\mathcal D}

\newcommand{\N}{\mathrm N}

\newcommand{\res}{\operatorname{Res}}
\title{\vspace{-2em}\bfseries\Large Large square divisors of a linear form times a cubic}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How often does a product of a linear form and a cubic have a large
square divisor? Choose a pair of coprime integers $(a,b)$ uniformly
from $a^2+b^2\le B^2$ with $b>0$. For any fixed integral binary cubic
$F$ irreducible over the rationals, the probability that $d^2$
divides $bF(a,b)$ for some $d>R$ is asymptotic to
$C_F\log(\min(R,\sqrt B))/R$ as $R$ tends to infinity with
$R\le B^{2/3-\delta}$ for fixed $\delta>0$.

Why does the logarithm stop growing at $\sqrt B$? The linear
factor $b$ is at most $B$, so it cannot supply the square of any
larger integer. We determine how the two factors share the large
square and give a second term through this change of scale. The
formula includes primes dividing both factors. We also evaluate
the leading constant for a quartic arising from an elliptic curve
of conductor eleven.
\end{abstract}

\section{A change of scale}
For a nonzero integer $n$ write
\[
 s(n)=\max\{d\ge1:d^2\mid n\}.
\]
For example, $72=2\cdot6^2$, so $s(72)=6$. We study how often
$s(n)$ is large when $n$ is the value of a quartic. Throughout
we take the uniform probability $\PP$ on
\[
 \D_B=\{(a,b)\in\Z^2:a^2+b^2\le B^2,\ b>0,\ \gcd(a,b)=1\},
 \qquad B\ge 2.
\]
The sign convention counts each primitive direction once, apart
from the horizontal direction where the quartic vanishes.

Fix an integral binary cubic $F$ irreducible over $\Q$ and write
$c=F(1,0)\ne0$. We allow arbitrary content and leading coefficient.
Put
\[
 U=s(b),\qquad k=b/U^2,\qquad V=s(kF(a,b)),\qquad D=s(bF(a,b)).
\]
Then $k$ is squarefree and $D=UV$ exactly, because dividing
$bF(a,b)$ by $U^2$ subtracts $v_p(U)$ from the square exponent
at every $p$. It is important to retain $k$ in the second factor. For example, take
$F(a,b)=2a^3+b^3$ and $(a,b)=(1,2)$. We have $s(2)=s(10)=1$
but $s(20)=2$. At a prime $p$ with $e=v_p(b)$ the rule is
\begin{equation}\label{cond}
 v_p(V)=\left\lfloor\frac{v_p(F(a,b))+(e\bmod 2)}2\right\rfloor .
\end{equation}
Only primes dividing $c$ can contribute this extra factor, since
$p\mid b$ implies $p\nmid a$. In particular $V=s(F(a,b))$ if
$c=\pm1$. The finitely many primes dividing $c$ enter the constant
and the distribution near the change of scale.
Write $K=\Q(\alpha)$ for
$F(\alpha,1)=0$, and $\rho=\res_{s=1}\zeta_K(s)$.

\begin{thm}\label{main}
For real $R\ge 2$, $Z\ge1$ and any $\ep>0$,
\begin{equation}\label{tail}
 \PP(D>R,\ U\le Z)=
 \frac{C_F}{R}\log\min\{R,\sqrt B,Z\}
 +O_{F,\ep}\!\left(R^{-1}+B^{-2/3+\ep}\right).
\end{equation}
The same formula without $Z$ gives $\PP(D>R)$. The positive constant
$C_F$ is given by \eqref{prod}. More precisely, for $0<\ep<1/4$,
\begin{equation}\label{two}
 \PP(D>R)=\frac{C_F\log R+C'_F}{R}
       +O_{F,\ep}\!\left(R^{-5/4}+B^{-1/2+\ep}\right),
\end{equation}
where $C'_F$ is given by \eqref{second}.
\end{thm}

In particular, with $R=B^\theta$ and fixed $0<\theta<2/3$, the
leading term is $C_F\min(\theta,1/2)B^{-\theta}\log B$.
Using $\log R$ throughout would overestimate the answer by a factor
$6/5$ at $\theta=3/5$. Formula \eqref{two} resolves the constant
term on $R\le B^{1/2-\delta}$. Theorem~\ref{transition} also gives the second term at and above the transition. The upper endpoint $2/3$ in the
first assertion reflects our error estimate.

\begin{cor}\label{split}
Let $R\to\infty$, $R\le B^{2/3-\delta}$ with $\delta>0$ fixed, and
$L=\min(R,\sqrt B)$. Uniformly for $0\le t\le1$ and $y\ge1$,
\[
 \PP\left(\frac{\log U}{\log L}\le t,\ \frac{D}{R}>y
          \ \middle|\ D>R\right)
 =\frac{t}{y}+O_{F,\delta}\left(\frac{1/y+B^{-\delta/2}}{\log L}\right).
\]
In particular the error is $O_{F,\delta}(1/(y\log L))$ up to
$y=B^{\delta/2}$.
\end{cor}
\begin{proof}
Use \eqref{tail} at $yR$ and $Z=L^t$ with $\ep=\delta/2$.
The logarithm is exactly $t\log L$. Multiply both probabilities
in the conditional ratio by $R$. The numerator is now
$C_F t(\log L)/y+O(1/y+B^{-\delta/2})$, while the denominator
is $C_F\log L+O(1)$. Division gives the estimate.
\end{proof}

For example, take $t=1/2$ and $y=2$. Among the points with
$D>R$, about one in four has both $U\le\sqrt L$ and $D>2R$.
The limit $t/y$ factors because the logarithmic share of the linear
factor and the size of the overshoot become independent.

\paragraph{Local constant.}
Take at each $p$ a Haar random pair $(a,b)\in\Z_p^2$ conditioned on
at least one coordinate being a unit. Let
$E_p=\EE\,p^{\lfloor v_p(bF(a,b))/2\rfloor}$ in this law. Then
\begin{equation}\label{prod}
 C_F=\rho\prod_p
 \left[(1-p^{-1}) E_p\prod_{\mathfrak p\mid p}
 (1-p^{-f_{\mathfrak p}})\right],
\end{equation}
where $f_{\mathfrak p}$ is the residue degree over $p$. For the example
\begin{equation}\label{example}
 F(a,b)=4a^3-4a^2b-40ab^2-79b^3
\end{equation}
we obtain $0.36556369<C_F<0.36564049$. Completing the square in
$y^2+y=x^3-x^2-10x-20$ gives $(2y+1)^2=F(x,1)$.
At $x=a/b$, multiplying by $b^4$ produces $bF(a,b)$. Removing
the maximal square gives its signed squarefree representative.
The count here weights directions, so several directions may give
the same quadratic twist.

\paragraph{Related results.}
Greaves \cite{Greaves} and Xiao \cite[Theorem 1.1]{Xiao} study
power-free values of binary forms. Helfgott \cite[\S\S3--5]{Helfgott}
develops a sieve for functions depending on square factors.
His Proposition 4.13 supplies precisely the large-prime estimate
we need for a cubic. We also give a direct proof of the weaker
version used here. Le Boudec \cite{LB} and Petit \cite[Theorem 1]{Petit}
study small rational points on quadratic twists. In that problem
the ordering is by the twist and the height of a point.
Here the variables are a direction of bounded Euclidean length and
a moving threshold on its square divisor. Our aim is a tail estimate
on both sides of $\sqrt B$, including how the two factors share
the square divisor. Related work on split quartics by Pouly
\cite{Pouly} counts coincidences of square classes among values
of a one-variable polynomial.

\paragraph{Why retain $b$?}
Replacing every prime simultaneously by its limiting local law
would allow $U>\sqrt B$. We instead keep the actual integer $b$
and model the remaining square divisor $V$ conditionally on
$b$, keeping the parity in \eqref{cond}. Section~\ref{compare} proves that the resulting error for
\emph{any} event in $(U,V)$ is $O_{F,\ep}(B^{-2/3+\ep})$.
An ordinary convolution then exposes the cutoff at $\sqrt B$.

\section{A finite model for the two square divisors}\label{compare}
All implicit constants may depend on $F$. Put
\[
 W(x)=\frac4\pi\sqrt{\max(1-x^2,0)}\quad(x\ge0),\qquad
 \int_0^\infty W(x)\,dx=1 .
\]
For each fixed positive $b$, choose $a_p$ independently with Haar
law on $\Z_p$, restricted to the units if $p\mid b$. Define $V_b$ by \eqref{cond} with $a_p$ in place
of $a$ at each $p$. Write $P_b$ for this law.
For $p\nmid b$ and $j\ge1$,
\[
 P_b(p^j\mid V_b)=p^{-2j}r_p(2j),\qquad
 r_p(t)=\#\{x\bmod p^t:F(x,1)\equiv0\bmod p^t\}.
\]
Indeed $a_p/b$ is uniform. At a prime dividing $b$ put $h=v_p(c)$,
$e=v_p(b)>0$ and $b=p^e b_0$. The unit $a_p/b_0$ is uniform
on $\Z_p^\times$. By homogeneity the valuation to use in
\eqref{cond} is that of $F(a_p/b_0,p^e)$. If $e>h$, the valuation
is exactly $h$. For $1\le e\le h$ we count unit roots of
$F(x,p^e)$ modulo $p^{2j-(e\bmod 2)}$.

All root counts just used are bounded in terms of $F$ alone.
At good primes this follows from simple lifting. At each other
prime only finitely many polynomials occur, all separable.
A B\'ezout identity bounds the derivative valuation by a constant
$h'$ at roots of sufficiently high precision. Two such roots in
the same class modulo $p^{h'+1}$ agree modulo $p^{t-h'}$ at depth
$t$, by Taylor expansion. This gives the bound. In particular,
for the finitely many primes dividing $c$, the probability above
is $O_F(p^{-2j})$ uniformly in $e$ and $j$. At the other primes
dividing $b$ it is zero. Hence $V_b$ is finite almost surely and
\begin{equation}\label{gv}
 g_v(b):=P_b(v\mid V_b)\ll_\ep v^{-2+\ep}.
\end{equation}
Use the finite measure
\begin{equation}\label{model}
 \mathcal M_B(A)=\frac{\zeta(2)}B\sum_{b\ge1} W(b/B)
       \frac{\varphi(b)}b\,P_b((s(b),V_b)\in A).
\end{equation}
The length of the horizontal slice is $(\pi B/2)W(b/B)$.
M\"obius inversion gives $|\D_B|=\pi B^2/(2\zeta(2))+O(B\log B)$.

\begin{lem}\label{tv}
Uniformly over all $A\subseteq\Z_{>0}^2$,
\[
 |\PP((U,V)\in A)-\mathcal M_B(A)|\ll_\ep B^{-2/3+\ep}.
\]
\end{lem}
We prove this in three steps. In raw counts the available error
is $B^{4/3+\ep}$. Throughout the proof, fixed multiples of an
arbitrarily small $\ep$ are absorbed by first decreasing $\ep$.

\subsection{Large square divisors}
Set $T=B^{2/3}$. For any integer $d\ge1$, the primitive solutions
of $d^2\mid bF(a,b)$ lie on $O_\ep(d^\ep)$ lattices of index $d^2$.
Indeed, for a prime power use the two disjoint projective charts
$(x,1)$ and $(1,y)$ with $p\mid y$ in the latter. The chart
polynomials are separable, so the preceding root bound applies.
Combine the resulting line congruences by the Chinese remainder theorem.
Each lattice contains $O(1+B^2/d^2)$ primitive directions in the
disk, since two distinct directions have determinant of absolute
value at least $d^2$ and hence angular separation at least $d^2/B^2$.

If $D>T$ and no prime factor of $D$ exceeds $T$, multiply prime
factors until the product $d$ first exceeds $T$. Summing the
preceding bound over $T<d\le T^2$ costs
$O_\ep(B^\ep(T^2+B^2/T))$. A prime $T<p\le B$ in $D$ costs at
most $O_\ep(B^\ep(B+B^2/T))$ in total. If $p>B$, it cannot divide $b$. The large-prime estimate we
need from \cite[Proposition 4.13]{Helfgott} is
\[
 \#\{(a,b)\text{ in our sample}: p^2\mid F(a,b)
       \text{ for some prime }p>B\}\ll_{F,\ep} B^{4/3+\ep}.
\]
After division by the sample size, this term alone costs
$O_\ep(B^{-2/3+\ep})$. Thus
\begin{equation}\label{big}
 \PP(D>T)\ll_\ep B^{-2/3+\ep}.
\end{equation}

Here is a second way to bound the large primes. The lattice count
already covers $B<p\le B^{4/3}$. Put $\theta=c\alpha$ and
$\xi=ca-\theta b\in\mathcal O_K$, so $\N_{K/\Q}\xi=c^2F(a,b)$.
For $p>B^{4/3}$ and $B$ sufficiently large, $b$ is a unit at $p$
and $p$ avoids the discriminant of $\theta$. Only one prime above $p$
can divide $\xi$, since $\theta$ must reduce to $ca/b$.
This prime $\mathfrak p$ has degree one. Hence
$(\xi)=\mathfrak p^2\mathfrak a$ with $\N\mathfrak a\ll B^{1/3}$.
Choose an integral ideal $\mathfrak c$ from a fixed list of class
representatives so that $\mathfrak p\mathfrak c=(\beta)$. Then
$\xi=\gamma\beta^2$ with $(\gamma)=\mathfrak a\mathfrak c^{-2}$.
For each $\mathfrak a,\mathfrak c$ we may choose $\gamma$ from
boundedly many generators modulo squares of units, with every
archimedean modulus comparable to $|\N\gamma|^{1/3}$. This follows
by reducing the vector of log moduli, after subtracting
$\tfrac13\log|\N\gamma|$ in each embedding, to a fixed fundamental
domain for twice the unit lattice. Multiplying $\gamma$ by the
square of a unit is compensated by the inverse unit on $\beta$.
The lower bound follows from $|\N\gamma|=\N\mathfrak a/
(\N\mathfrak c)^2\gg_F1$. Thus $\beta$ has three integral
coordinates of size $O(\sqrt B)$ in a fixed integral basis.
The coefficient of $\theta^2$ in $\gamma\beta^2$ must vanish.
This is a nonzero quadratic polynomial in the coordinates, since
squares span $K$ over $\Q$ by polarization. It has $O(B)$ zeros in
the box by the polynomial grid bound (fix two variables and count roots, treating vanishing leading coefficients by induction). Once $\gamma,\beta$ are specified the coefficients of $1$ and
$\theta$ in $\gamma\beta^2$ recover $ca$ and $-b$. The $O(B^{1/3})$ choices of $\mathfrak a$ give the claimed
estimate independently.

Under \eqref{model}, the moment of $(s(b)V_b)^{1-\ep}$ is bounded
uniformly in $B$. Indeed \eqref{gv} bounds the conditional moment,
and the mean contribution of $s(b)^{1-\ep}$ is bounded by
$\sum_{u\ge1}u^{1-\ep}/u^2$. Thus \eqref{big} holds for the model too.

\subsection{Comparison on divisibility events}
For $q=uv\le T$ let $N(u,v)$ count $u\mid U$, $v\mid V$ in $\D_B$.
The corresponding raw model count is
\[
 M(u,v)=\frac{\pi B}{2}\sum_{u^2\mid b} W(b/B)\frac{\varphi(b)}b g_v(b).
\]
We claim
\begin{equation}\label{sumerr}
 \sum_{uv\le T}|N(u,v)-M(u,v)|\ll_\ep B^{4/3+\ep}.
\end{equation}
When $v\le B^{1/6}$, fix $b$ divisible by $u^2$. The local description above gives
$O_\ep(v^\ep)$ classes for $a$ modulo a common modulus. At primes
of $v$ dividing $b$ the test is either constant on units or
specifies unit classes, and at the other primes it specifies
ordinary root classes. Impose primitivity at the remaining primes
of $b$ by inclusion-exclusion. Their product is coprime to the
modulus of the classes. Rounding each interval count costs
$O(1)$, so the error for this $b$ is $O_\ep(B^\ep)$. The main
density is exactly $\varphi(b)g_v(b)/b$, since each class forced
to be a unit already includes the unit restriction.
The total error is
$O_\ep(B^{1+1/6+\ep}\sum_u u^{-2})$.

For $v>B^{1/6}$ let $\delta(u,v)$ be the density of the event
including primitivity, with independent unconditioned Haar pairs at
all primes. It equals the product of local densities, including
$1-p^{-2}$ at $p\nmid uv$. First,
\begin{equation}\label{modelerror}
 M(u,v)=\frac{\pi B^2}{2}\delta(u,v)+O_\ep(B^{1+\ep}v^{-2+\ep}).
\end{equation}
Outside $p\mid c$ the local probabilities for $p\mid v$ depend
only on whether $p\mid b$. At $p\mid(c,v)$ retain the exact
valuation $e$ up to $\lfloor3\log B/\log p\rfloor$. Larger
valuations never occur for the positive integers $b\le B$, and
their omitted Haar mass is $O_F(B^{-3})$. Express each exact
valuation by $\id_{p^e\mid b}-\id_{p^{e+1}\mid b}$. Multiplying
these expansions gives a sum of indicators $\id_{l\mid b}$
with total absolute coefficient $O_\ep(B^\ep v^{-2+\ep})$
by the local bounds in \eqref{gv}. The omitted density is
$O_{F,\ep}(B^{-3}v^{-2+\ep})$ by the same bounds conditional on $b$.
Expand $\varphi(b)/b=\sum_{k\mid b}\mu(k)/k$.
Summing $W(b/B)$ on multiples of $[u^2,l,k]$ gives
$B/[u^2,l,k]+O(1)$ by monotonicity. Extending the main sum over
$k>B$ costs $O(1)$ before the outside factor $B$, since
$[u^2,l,k]\ge k$. Conditioning first on $b$ locally gives $\delta(u,v)$ up to
the omitted mass just bounded. As $u\le\sqrt B$ whenever
$uv\le T$ in this range, the errors in \eqref{modelerror} sum to
$O_\ep(B^{1+1/2-1/6+\ep})$.

To count $N(u,v)$ we describe the required lattices explicitly.
Put $i=v_p(u)$, $j=v_p(v)$, $h=v_p(c)$ at a prime dividing $q$.
When $j=0$, simply require $p^{2i}\mid b$. For $j>0$ there are
three cases on primitive points.
\begin{enumerate}
\item If $p\nmid b$, we need $i=0$ and
$a\equiv xb\bmod p^{2j}$ for a root $x$ of $F(x,1)$.
This congruence itself forces $b$ to be a unit on primitive points.
\item If $1\le e=v_p(b)\le h$, require $e\ge2i$ and put
$t=2j-(e\bmod 2)$, $l=\max(t,e+1)$. Use the lines
\[
 b\equiv ya\bmod p^l,\qquad v_p(y)=e,\qquad
 F(1,y)\equiv0\bmod p^t .
\]
Primitivity forces $a$ to be a unit. The number of lines is
$O_F(1)$ by separability and $l-t\le h$.
\item If $e>h$, we need $e\ge2i$ and
$2j\le h+(e\bmod 2)$. This is possible only at $p\mid c$.
For each admissible $e\le\lfloor3\log B/\log p\rfloor$ subtract
the line $p^{e+1}\mid b$ from $p^e\mid b$. The discarded
valuations have total local mass $O_F(B^{-3})$ and give no
integer points with $0<b\le B$.
\end{enumerate}
Combining the lines by the Chinese remainder theorem gives a signed
sum of $O_\ep(B^\ep)$ lattices with cyclic quotient.
At each prime there is one primitive linear condition per term.
The number of terms is at most
$C_0^{\,\omega(q)}(1+\log B)^{O_F(1)}\ll_{F,\ep} B^\ep$,
where the logarithms occur only at the fixed primes dividing $c$
and $C_0$ here denotes any sufficiently large constant.
Each index $m$
satisfies $m\gg_F q^2$ and $m\le B^{O_F(1)}$. Indeed in the
second case $2i\le h$ and $l\ge2j-1$, and in the third case
$2j\le h+1$. The losses occur only at the fixed primes dividing $c$.
The corresponding signed local densities sum to $\delta(u,v)$ up
to $O_F(B^{-3})$.

Each lattice has shortest nonzero length $\lambda\gg_F\sqrt q$.
On all its vectors $q^2\mid c\,bF(a,b)$, by homogeneity on the
first two branches and the bound on $j$ in the third. More
explicitly, the second branch gives at least $e+t\ge2i+2j$
powers of $p$ in $bF$, and on the third $h+e\ge2i+2j$ since
$e\ge2i+(e\bmod 2)$. For $b\ne0$ the quartic is nonzero and
bounded by a constant times the fourth power of the length.
For $b=0$ the first branch forces $p^{2j}\mid a$ and the second
forces $p^{l-e}\mid a$. The loss in the latter and the entire
third-branch contribution to $v^2$ are bounded in terms of $c$.
Indeed $2j-(l-e)\le h+1$ in the second case, and $2j\le h+1$
in the third. Both can occur only at primes dividing $c$.
Thus $|a|\gg_F v^2>B^{1/3}\ge\sqrt q$ for nonzero horizontal vectors.

For a lattice of determinant $m$ and first minimum $\lambda$,
the count of nonzero points of a half disk of radius $H$ is
$\pi H^2/(2m)+O(H/\lambda)$. For $H<\lambda$ use $m\gg\lambda^2$.
Otherwise sum along lines parallel to a shortest vector, spaced
$m/\lambda$ apart. Rounding costs $O(1+H\lambda/m)$, and replacing
the sum of chord lengths by the integral costs $O(H/\lambda)$
after division by the point spacing. This last bound uses the
bounded variation $O(H)$ of the slice lengths.
For primitivity use M\"obius inversion with
$\Lambda_k=\{z:kz\in\Lambda\}$. Its index is $m/(k,m)$, and
its first minimum is at least $\lambda/(k,m)$ since
$(k,m)\Lambda_k\subseteq\Lambda$. Therefore the total rounding
error per lattice is
\[
 \ll\frac{B}{\lambda}\sum_{k\le B}\frac{(k,m)}k
 \ll_\ep B^{1+\ep}q^{-1/2}.
\]
The tail of the main term is
$\ll (B^2/m)\sum_{k>B}(k,m)/k^2\ll B\tau(m)/m$ by summing
over divisors of $m$. The resulting density is
$\sum_{k\ge1}\mu(k)(k,m)/(mk^2)$, exactly the local primitive
density on that lattice. The discarded local masses cost $O_F(B^{-1})$ per pair in raw counts.
Summing errors over $uv\le T$ costs $O_\ep(B^{1+\ep}\sqrt T)$,
proving \eqref{sumerr}.

\subsection{From divisibility to the full distribution}
We know how often $U$ and $V$ are multiples of two prescribed
integers. To recover the probability of any event $A$, we undo
both divisibility sums by M\"obius inversion.
For $f=\id_A$ put
$h(u,v)=\sum_{d\mid u,e\mid v}\mu(u/d)\mu(v/e)f(d,e)$.
Then $f(U,V)=\sum_{u\mid U,v\mid V}h(u,v)$. Truncating at $uv\le T$
is exact on $UV\le T$, and the total absolute weight is
$\ll_\ep(UV)^\ep$. For the actual count use $D\ll B^2$ and
\eqref{big}. For the model apply the moment bound above to
$(s(b)V_b)^\ep\id_{s(b)V_b>T}$. Both losses are
$O_\ep(B^{-2/3+\ep})$ in probability. Now \eqref{sumerr}, with
$|h(u,v)|\le\tau(u)\tau(v)$, proves Lemma~\ref{tv} after normalization.

\section{The logarithm and its cutoff}\label{convol}

If the linear factor supplies a square root of size $u$, the
remaining factor must supply more than $R/u$. The first weight
is roughly proportional to $1/u^2$ and the second tail to $u/R$.
Their product suggests a harmonic sum divided by $R$. The point of
the calculation below is to find its constant and its upper limit
while accounting for dependence at shared primes.
Write $b=ku^2$ with $k$ squarefree. Let $a(n)$ count integral ideals
of norm $n$ in $K$. We use
\begin{equation}\label{ideal}
 \sum_{n\le x}a(n)=\rho x+O_K(x^{2/3}),\qquad
 \sum_{n>x}\frac{a(n)}{n^2}=\frac{\rho}{x}+O_K(x^{-4/3})\quad (x\ge1).
\end{equation}
The first is the classical ideal-counting estimate in degree three
\cite[Theorem 19.8]{Suth}. The second follows by partial summation.
Define nonnegative coefficients
\[
 A(k,u,v)=\mu^2(k)\frac{\varphi(ku^2)}{ku^2}\,v^2P_{ku^2}(V_{ku^2}=v).
\]
For $\Re s,\Re t,\Re w>1$ write
\begin{equation}\label{Euler}
 \sum_{k,u,v\ge1}\frac{A(k,u,v)}{k^s u^t v^w}
 =\zeta(s)\zeta(t)\zeta_K(w)\,H(s,t,w),\qquad
 H(s,t,w)=\sum_{m,l,d\ge1}\frac{h_{mld}}{m^s l^t d^w}.
\end{equation}
The new coefficients $h_{mld}$ are unrelated to the inversion
weights above. The series for $H$ converges absolutely whenever
all three real parts exceed $1/2$.

Indeed, write $X=p^{-s}$, $Y=p^{-t}$, $Z=p^{-w}$ and put
\[
 A_{p,e}(Z)=\sum_{j\ge0}p^{2j}P_b(v_p(V_b)=j)Z^j
 \quad\text{for any }b\text{ with }v_p(b)=e .
\]
These series depend only on $e$. Before removing the three zeta
factors the local series is
\begin{equation}\label{local}
 A_{p,0}(Z)+(1-1/p)\sum_{e\ge1}
 X^{e\bmod 2}Y^{\lfloor e/2\rfloor} A_{p,e}(Z).
\end{equation}
For $e>v_p(c)$ the series $A_{p,e}$ is a single monomial with
exponent $\lfloor(v_p(c)+(e\bmod 2))/2\rfloor$. At good primes
it is one for every $e\ge1$, so the second term reduces to
$(1-1/p)((1+X)/(1-Y)-1)$.
The constant terms at different primes are included in this formula.
For a good prime put $r=r_p(1)$. The first summand is
$1-r/p^2+r(1-p^{-2})Z/(1-Z)$ by lifting, and the coefficient of
$p^{-w}$ in the local Dedekind zeta series is $r$.
After multiplication by
$(1-X)(1-Y)\prod_{\mathfrak p\mid p}(1-Z^{f_{\mathfrak p}})$,
the sum of the absolute coefficients weighted by
$|X|,|Y|,|Z|\le p^{-\sigma}$, excluding the constant term,
is $O(p^{-1-\sigma}+p^{-2\sigma})$ for fixed $\sigma>1/2$.
The constant term is $1+O(p^{-2})$. The finitely many other
local series converge for $\sigma>0$ by the bounded root counts.
This proves the claim, including the case of a vanishing local
constant term. The products can equally be obtained by first
restricting the independent choices to finitely many primes and
then passing to the limit using \eqref{gv}.

Set $J(x)=x^2\sum_{i\ge1}W(ix^2)$ for $x>0$. By monotonicity
\[
 0\le J(x)\le1,\qquad J(x)=0\ (x\ge1),\qquad
 J(x)=1+O(x^2)\ (0<x\le1).
\]
For $A,r,z>0$ define
\[
 T(A,r,z)=
 \sum_{j\le z}\frac{J(j/\sqrt A)}{j^2}
 \sum_{n>r/j}\frac{a(n)}{n^2}.
\]
Here $z=\infty$ is allowed. Summing the unrestricted variable of
$\zeta(s)$ first in \eqref{Euler} gives the exact identity
\begin{equation}\label{identity}
 \mathcal M_B(UV>R,\ U\le Z)=\zeta(2)
 \sum_{m,l,d}\frac{h_{mld}}{m l^2 d^2}\,
 T\left(\frac{B}{ml^2},\frac R{ld},\frac Zl\right).
\end{equation}
Indeed divide $A(k,u,v)$ by $v^2$ to recover the probability
weight. In \eqref{Euler} the indices are $k=mi$, $u=lj$, $v=dn$,
so the ideal series contributes $a(n)/(dn)^2$.
The linear factor has imposed its size limit through $J$.

Write $\log^+x=\max(0,\log x)$. Uniformly in the parameters,
\[
 T(A,r,z)=\frac{\rho}{r}\log^+\min(r,\sqrt A,z)+O(1/r).
\]
For $j\le M=\min(r,\sqrt A,z)$ use \eqref{ideal}. The errors
are bounded by a constant times
$r^{-4/3}\sum_{j\le r}j^{-2/3}$ and
$(Ar)^{-1}\sum_{j\le\sqrt A}j$, both $O(1/r)$.
Terms with $j>r$ cost $O(1/r)$ directly. Replacing the logarithm
in \eqref{identity} by $\log\min(R,\sqrt B,Z)$ changes it by at most
$\log(mld)$. Absolute convergence therefore proves \eqref{tail}
with $C_F=\zeta(2)\rho H(1,1,1)$, by Lemma~\ref{tv}.

For a Haar pair conditioned on primitivity the probability that
$v_p(b)=a$ equals $(1-p^{-1})p^{-a}/(1-p^{-2})$ times $1$ for
$a=0$ or $1-p^{-1}$ for $a>0$. Weighting by the local part of
$UV$ shows that \eqref{local} at $s=t=w=1$ equals
$(1-p^{-2})E_p/(1-p^{-1})$. This proves \eqref{prod}, and
every factor is positive.

\section{The second term below the transition}
Take $Z=\infty$ in \eqref{identity} and replace every $J$ by $1$.
In the inner sum the error is bounded by a constant times
\[\sum_{j\ge1}j^{-2}\min(1,j^2/A)\ll\min(1,A^{-1/2}).\]
Use $A^{-1/2+\ep}$ and absolute convergence of
$H(1/2+\ep,1+2\ep,2)$ to bound the full change by
$O_\ep(B^{-1/2+\ep})$.

Put $a_*(n)=\sum_{d\mid n}a(d)$, write $\gamma$ for Euler's
constant, and let $\gamma_K$ be the constant term of $\zeta_K$
at $1$ divided by $\rho$. For $x\ge1$,
\[
 \sum_{n\le x}a_*(n)=\rho x(\log x+\gamma+\gamma_K-1)+O(x^{3/4}).
\]
Indeed split $jn\le x$ at $j\le x^{1/4}$ and $n\le x^{3/4}$,
subtracting the common rectangle. The first sum uses \eqref{ideal}
with error $O(x^{2/3}\sum_{j\le x^{1/4}}j^{-2/3})$.
In the second, rounding $x/n$ costs $O(x^{3/4})$ and
$\sum_{n\le y}a(n)/n=\rho(\log y+\gamma_K)+O(y^{-1/3})$
by partial summation of \eqref{ideal} and the Laurent expansion.
The common rectangle contributes $\rho x+O(x^{3/4})$.
Consequently
\[
 \sum_{k>r}\frac{a_*(k)}{k^2}
 =\frac{\rho}{r}(\log r+1+\gamma+\gamma_K)+O(r^{-5/4}).
\]
This remains true for $0<r<1$ by enlarging the error constant.
The left side is exactly the inner sum with $J$ removed.
Insert $r=R/(ld)$ and use absolute convergence of
$H(1,3/4,3/4)$ for the error. This proves \eqref{two} with
\begin{equation}\label{second}
 C'_F=C_F\left(1+\gamma+\gamma_K+
  \frac{(\partial_t+\partial_w)H(1,1,1)}{H(1,1,1)}\right).
\end{equation}
In particular no derivative in the squarefree variable $k$ occurs.

\section{The second term at and above the transition}
The first approximation treats the linear factor as if it had
no upper bound. When $R$ is comparable to $\sqrt B$ we must
measure exactly what this adds. We do so with a single function
of $R/\sqrt B$ that also gives the limiting constants on both sides.

For $u,y>0$ put
\[
 L_K(u)=\sum_{n>u}\frac{a(n)}{n^2},\qquad
 \Psi(y)=y\int_0^\infty \frac{1-J(x)}{x^2}\,L_K(y/x)\,dx.
\]
Here $L_K$ denotes a tail of a series of positive terms.
The integral converges since $1-J(x)\ll\min(x^2,1)$.
Define
\begin{equation}\label{profile}
 \mathcal P(y)=\zeta(2)\sum_{m,l,d}
 \frac{h_{mld}}{mld}\,\Psi\left(\frac{y\sqrt m}{d}\right).
\end{equation}

\begin{thm}\label{transition}
For $B,R\ge2$ and $0<\ep<1/4$ one has
\begin{align}
 R\PP(D>R)
 &= C_F\log R+C'_F-\mathcal P(R/\sqrt B)\notag\\
 &\quad +O_{F,\ep}\big(R^{-1/4}+B^{-1/4+\ep}
                              +RB^{-2/3+\ep}\big).\label{refined}
\end{align}
The function $\mathcal P$ is continuous, $\mathcal P(y)\ll_F y^{1/2}$
for $0<y\le1$, and for $y\ge1$,
\[
 \mathcal P(y)=C_F\log y+C'_F-C_F^++O_F(y^{-1/3}),
\]
where, with $I=\int_0^1(1-J(x))\,dx/x$,
\[
 C_F^+=C_F\left(\gamma-I+
 \frac{(\tfrac12\partial_s+\partial_t)H(1,1,1)}{H(1,1,1)}\right).
\]
In particular the two-term numerator above the transition is
$C_F\log\sqrt B+C_F^++o(1)$ when $R/\sqrt B\to\infty$ and
$R\le B^{2/3-\delta}$ for fixed $\delta>0$.
\end{thm}

\begin{proof}
We estimate the difference made by removing $J$ in Section~4.
Put $H_0=\sqrt A$, $y=r/H_0$ and
$f_y(x)=y(1-J(x))L_K(y/x)/x^2$.
After multiplication by $r$, the difference between the unrestricted
sum and $T(A,r,\infty)$ is exactly
\[
 \frac1{H_0}\sum_{j\ge1} f_y(j/H_0).
\]
We show that this equals $\Psi(y)+O_\kappa(H_0^{-\kappa})$
for any fixed $0<\kappa<1/2$, uniformly in $y$.

On a dyadic interval $[u,2u]$, $yL_K(y/x)$ increases and is $O(u)$
by \eqref{ideal}, including when $y/x<1$. The variation of $J$
there is $O(1)$: the decreasing sum $\sum_i W(ix^2)$ is
$O(u^{-2})$, and $x^2$ has size and variation $O(u^2)$.
Thus $f_y$ has variation $O(1/u)$ on this interval, and
$|f_y(x)|\ll\min(x,1/x)$ everywhere.
If $H_0\ge1$, discard $x\le H_0^{-1/3}$ in both the integral
and sum at cost $O(H_0^{-2/3})$. Above this point, summing the
variation bounds times the mesh $1/H_0$ gives the same error
(including endpoint contributions). If $H_0<1$, the integral up to
the first mesh point is $O(1+|\log H_0|)$, the first summand
including its mesh factor is $O(1)$, and the remaining variation
error is $O(1)$. These estimates prove the assertion.

Insert this comparison into \eqref{identity}. After multiplying by
$R$, the summed error is $O_\kappa(B^{-\kappa/2})$ by absolute
convergence at $(1-\kappa/2,1-\kappa,1)$. Taking
$\kappa=1/2-2\ep$ and using Lemma~\ref{tv} gives \eqref{refined}.

For $y\le1$, $\Psi(y)\ll y$ by boundedness of $L_K$. For $y\ge1$,
the part with $x\le1$ is $\rho I+O(y^{-1/3})$ by \eqref{ideal}.
Substitute $u=y/x$ in the remaining integral to get
\[
 \int_0^y L_K(u)\,du
 =\sum_{n\le y}\frac{a(n)}n+y L_K(y)
 =\rho(\log y+\gamma_K+1)+O(y^{-1/3}).
\]
Thus the expansion $\Psi(y)=\rho(\log y+\gamma_K+1+I)+O(y^{-1/3})$
holds also for $0<y<1$ by enlarging the error.
Continuity follows by dominated convergence on compact $y$-intervals
since the jumps occur on a countable set of $x$ for each fixed $y$.
In particular $\Psi(y)\ll y^{1/2}$ globally. The small-$y$ bound
and continuity of \eqref{profile} now follow from convergence at
$(3/4,1,1)$. For the large-$y$ expansion use convergence at
$(7/6,1,2/3)$ for the error. The term $\log(\sqrt m/d)$ contributes
$(-\tfrac12\partial_s+\partial_w)H(1,1,1)$ before multiplication
by $\rho\zeta(2)$. Subtracting from \eqref{second} gives $C_F^+$.
\end{proof}

\paragraph{A direct check above the transition.}
One can recover $C_F^+$ without the profile integral.
As $H_0\to\infty$, a Riemann sum gives
\[
 \sum_{j\ge1}\frac{J(j/H_0)}j
 =\log H_0+\gamma-I+o(1).
\]
Indeed subtract the harmonic sum through $H_0$ and integrate
$(J(x)-1)/x$ on $(0,1]$, a bounded function with a continuous extension to zero. When $r\ge H_0\ge1$, \eqref{ideal} gives
\[
 r T(H_0^2,r,\infty)=\rho\sum_{j\ge1}\frac{J(j/H_0)}j
                  +O((H_0/r)^{1/3}).
\]
For $0<r<H_0$ the same error suffices, since the omitted harmonic
tail from $r$ to $H_0$ costs $O(1+\log(H_0/r))$. If $H_0<1$
both sums vanish. On inserting this into \eqref{identity}, the error
after multiplication by $R$ is $O((\sqrt B/R)^{1/3})$ by convergence
at $(7/6,1,2/3)$. For the main term, subtract $\log\sqrt B$ in
each summand. What remains is bounded by $O(1+\log(ml))$ even
when $H_0<1$. Dominated convergence now gives the correction
$\gamma-I-\tfrac12\log m-\log l$ inside the weighted sum.
This yields exactly $C_F^+$.

\section{The conductor 11 example}
For \eqref{example}, reduction modulo $3$ proves irreducibility.
If $b$ is even and $a$ odd then $F(a,b)\equiv4\bmod8$.
Thus $V=s(F(a,b))$ even at the common prime two. For each prime let $N_p(e)$ count the
projective roots of $bF(a,b)$ modulo $p^e$. There are
$p^e+p^{e-1}$ equally likely projective classes under primitive
Haar measure. Summing the increments of $p^j$ gives
\begin{equation}\label{Ep}
 E_p=1+\frac{p-1}{p+1}\sum_{j\ge1}\frac{N_p(2j)}{p^j}.
\end{equation}
The discriminant of $F(x,1)$ is $-16\cdot11^5$. For $p\ne2,11$
there are $1+r_p(1)$ roots at every depth, giving
$E_p=1+(1+r_p(1))/(p+1)$.

At $2$ the chart $b=1$ gives no roots. In the chart $a=1$ with
$b$ even the valuation is $2+v_2(b)$. Hence $N_2(2)=2$ and
$N_2(2j)=4$ for $j\ge2$, giving $E_2=2$.
At $11$ the horizontal root and the simple affine root $2$ each
lift uniquely. The other affine root is $5$ modulo $11$.
The derivative $12x^2-8x-40$ has a unique zero $z\equiv5\bmod11$
in $\Z_{11}$ by simple lifting. At $z$ the cubic has valuation
five: the resultant with its derivative has valuation five and
the other derivative root gives a unit. The quadratic coefficient
at $z$ is a unit, so for $x\equiv5\bmod11$ the valuation is
$\min(5,2v_{11}(x-z))$. Therefore the even-depth counts are
$13,123,2,2,\ldots$, giving $E_{11}=17/6$.

To spell out the field factor, let $\eta>1$ solve
$\eta^3-\eta^2-\eta-1=0$. Direct substitution gives
$F((4\eta^2-\eta-3)/2,1)=0$. The polynomial of $\eta$ has
discriminant $-44$. The shift by $1$ gives an Eisenstein
polynomial at $2$, so the order is maximal there, and no odd
prime square divides the discriminant. At $2$ there is one prime
of degree one, and at $11$ there are two primes of degree one by
factorization modulo $11$. For $p\ne 2,11$ the splitting degrees
are $(3)$, $(1,2)$ or $(1,1,1)$ according as $r_p(1)=0,1,3$.

The Minkowski bound $(4/\pi)(6/27)\sqrt{44}<2$ gives class number
one. The unit $\eta$ is fundamental. Otherwise there would be a
unit with real value $1<u\le\sqrt\eta<1.36$. Its conjugates have
modulus $u^{-1/2}$, so its minimal polynomial
$x^3-Ax^2+Bx-1$ has $0\le A\le3$. But
\[
 B-A=(u-1)(A-u-1-1/u).
\]
For $1\le A\le3$ this lies strictly between $-1$ and $0$.
For $A=0$ the only possible integer is $-1$, giving a polynomial
of discriminant $-23$, impossible in this field. The analytic
class number formula \cite[Theorem 19.12]{Suth} yields
$\rho=2\pi\log\eta/\sqrt{44}$.

Finally, at a good prime put $k=1+r_p(1)\le4$ and $x=1/p$.
The local factor of \eqref{prod} is at most
$(1-x)^k(1+kx)\le1$. It is at least
$(1-x)^k(1-x^2)(1+kx/(1+x))\ge1-21x^2$
for $p>20$, by $(1-x)^k\ge1-kx$.
Hence truncation at $P\ge 22$ leaves a multiplier in
$[1-21/P,1]$. The accompanying integer arithmetic computation
at $P=100000$ gives the enclosure in Section~1.
It uses the degree of $\gcd(x^p-x,x^3-x^2-x-1)$ over $\mathbb F_p$
for each good prime. The two theorems use the exact product.

\paragraph{Scope.}
The estimate counts large square divisors without any conjecture on
zeros of $L$-functions. It supplies no cancellation for a sum with
quadratic characters evaluated at the remaining squarefree parts.
The range $R$ of order $B^{2/3}$ or larger remains open here.

\paragraph{Computations and authorship.}
OpenAI Codex developed the argument and wrote the manuscript and check
programs with direction from Zhongpai Gao. Two of the programs use distinct
root counts to check the leading constant. The additional local checks test the common primes in
\eqref{cond}. The finite enumerations illustrate the distribution. The proofs of the estimates are analytic.


\begin{thebibliography}{9}
\raggedright
\bibitem{Greaves}
G.~Greaves, \href{https://doi.org/10.1093/qmath/43.1.45}{Power-free values
of binary forms}, Quart. J. Math. Oxford Ser. (2) \textbf{43} (1992), 45--65.
\bibitem{Helfgott}
H.~A. Helfgott, \emph{On the square-free sieve},
\href{https://arxiv.org/abs/math/0309109v4}{arXiv:math/0309109v4}, 2004.
\bibitem{LB}
P.~Le Boudec, \emph{Height of rational points on quadratic twists of a
given elliptic curve}, \href{https://arxiv.org/abs/1404.7738}{arXiv:1404.7738}.
\bibitem{Petit}
J.~Petit, \emph{On the number of quadratic twists with a rational point
of almost minimal height}, \href{https://arxiv.org/abs/2004.02500v3}{arXiv:2004.02500v3}.
\bibitem{Pouly}
B.~Pouly, \emph{Square-class collisions and complete fourth moments for
two split quartics}, \href{https://hexagonmath.org/2611.01197v1}{Hexagon 2611.01197v1}.
\bibitem{Suth}
A.~V. Sutherland, \emph{The analytic class number formula},
\href{https://math.mit.edu/classes/18.785/2018fa/LectureNotes19.pdf}{MIT 18.785, Lecture 19}, 2018.
\bibitem{Xiao}
S.~Y. Xiao, \emph{Power-free values of binary forms and the global
determinant method}, \href{https://arxiv.org/abs/1505.05587v2}{arXiv:1505.05587v2}.
\end{thebibliography}
\end{document}